\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,fancyhdr,booktabs,tikz}
\definecolor{ink}{HTML}{143856}
\definecolor{accent}{HTML}{006C69}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdfauthor={Kezhuo Yang and Xiaobin Ma},pdftitle={Angular concavity and the range of supercritical Minkowski problems}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}

\newcommand{\Sph}{S^{n-1}}
\newcommand{\HH}{\mathcal H}
\newcommand{\M}{\mathcal M}
\newcommand{\C}{\mathcal C}

\newcommand{\ii}{\mathbf{1}}
\DeclareMathOperator{\vol}{vol}
\newcommand{\B}{\mathbb B}

\newcommand{\D}{\mathcal D}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\dd}{\,d}

\begin{document}
\begin{center}
{\Large\bfseries\color{ink}Angular concavity and the range of supercritical\\[3pt]Minkowski problems\par}
\vspace{9pt}
\begin{tabular}{@{}c@{\hspace{1.4em}}c@{}}
\href{https://orcid.org/0009-0008-8261-0596}{\textbf{Kezhuo Yang}} &
\href{https://orcid.org/0009-0009-4551-1916}{\textbf{Xiaobin Ma}}\\[2pt]
{\small Shanghai Jiao Tong University} &
{\small South China University of Technology}
\end{tabular}\\[6pt]
{\small Preprint \quad $\cdot$ \quad 27 December 2026}
\end{center}

\begin{abstract}
We study the range of dual curvature measures of order $q>n$
and of cone chord measures of order $s>n+1$. We prove sharp
subspace bounds, show that all the strict bounds together can
fail to imply existence and construct smooth positive even data
with at least $2^n-1$ symmetric solutions. A planar example
with fixed normals has six solutions at degree zero and a curved,
nonconvex range boundary. For arbitrary nonzero finite positive
Borel measures we give a variational range test. On a sufficiently
small cone a variance bound yields concavity of the logarithm
of a weighted radial integral in the log support data. This
reduces reconstruction to concave programs coupled by finitely
many cone masses in each size class. For symmetric solutions
a linear change of coordinates bounds the number of parameters
in terms of dimension and order alone. Without symmetry the
test uses a countable exhaustion. In general it requires exact
optimization values.
\end{abstract}

\section{The range question}

For a convex body $K\subset\R^n$, $n\ge2$, containing zero in its
interior, write $h_K,\rho_K,N_K$ for support function, radial
function and almost everywhere defined outer unit normal. For
$q>n$ the normalized dual curvature measure is
\begin{equation}\label{dc}
 P_K=(u\mapsto N_K(\rho_K(u)u))_\#
 \left(\frac{\rho_K^q\,du}{\int_{\Sph}\rho_K^q\,du}\right).
\end{equation}
Here $du$ is spherical area. The unnormalized measure in
\cite{HLYZ} has total mass $\int\rho_K^q\,du/n$. Given a probability
$P$, when does $P=P_K$ hold? One dilation then recovers any
specified positive total mass. A second version requires $K=-K$
and has even input. These two questions are kept separate throughout.

A natural attempt is to maximize
$\log\int\rho_K^q-q\int\log h_K\dd P$.
In this range logarithmic concavity fails \cite{XY}. Even isolated
solutions can be missed by maximization. Topological degree has a
different limitation. In Section~\ref{sec:plane} we keep the normals
fixed and vary the mass of one pair. Inside a single degree-zero
region the number of symmetric solutions takes the values
$4,6,4,0$ on successive open intervals. The sharp subspace bounds
of Theorem~\ref{c-th:upper} also fail to distinguish these intervals near the
last transition.

Our approach keeps track of \emph{how much radial mass lies in
each of a finite collection of cones}. With those weights fixed in
a sum of logarithms, every critical body maximizes a concave
functional. Recovering the weights is a finite-dimensional problem.
We state the result here in terms of what information it requires.
Section~\ref{sec:criterion} gives all constants and formulas.

\begin{theorem}[Range criterion]\label{th:main}
Fix either the unrestricted or the symmetric problem. For every
$L>0$ there is an explicit nonnegative number $\D_L(P)$, defined
by \eqref{test}, with the following properties.
\begin{enumerate}
\item $\D_L(P)=0$ if and only if a solution exists with
$\max h_K/\min h_K\le e^L$. Thus the full range is
$\bigcup_{k=1}^\infty\{P:\D_k(P)=0\}$. This includes measures
with atoms, singular continuous parts, and mass exactly at a
subspace threshold.
\item The test uses two continuous convex functions on a finite
simplex. Their values are uniform limits of explicit finite
concave programs with data entering only through masses of cells
on the normal sphere. The outer minimum and maximum can also
be taken by limits over finite nets. There is a bijection between
the zero witnesses in the simplex and the solutions in this
size class modulo dilation.
\item For the symmetric problem one can replace the exhaustion by
a single search over a matrix of norm one and a simplex of
dimension bounded solely in terms of $n,q$. A positive determinant
test \eqref{det} handles the singular boundary.
\end{enumerate}
The same conclusions hold for the normalized cone chord measure of
order $s>n+1$, with the homogeneity $q=n+s-1$.
\end{theorem}

This is an implicit characterization by inequalities on values
of optimization problems. An equality at zero can require a limit.
We give a separate finite algebraic decision procedure for atomic
algebraic data at even integral excess. For general inputs the
substantial point is the split into a bounded number of potentially
nonconcave variables on each chart and a uniquely determined shape
for each interior choice of their weights. The program sizes can be
large. Theorem~\ref{th:curved} rules out even a finite Boolean
combination of linear mass inequalities for fixed normals.

\paragraph{Related results.}
Huang, Lutwak, Yang and Zhang \cite{HLYZ} and Lutwak, Xi, Yang
and Zhang \cite{LXYZ} formulate the respective inverse problems.
For even data and $0<q<n$ see \cite{BLYZZ}. Chen and Li
\cite{CL} prove planar existence for densities bounded above and
below by positive constants. Monahan \cite{Mon} uses degree for
classes of discrete configurations. Xiong and Yang \cite{XY}
give nonuniqueness above $n$. The paired degree calculation used in the planar example is given in \cite{degree}.
The local variance argument is motivated by estimates for
transport potentials \cite{DM,LM}. Here the cost comes from a
logarithmic support constraint and the radial density itself
varies with the potential. For comparison, in the Gauss
image problem \cite{Ber} the source law on rays is given
in advance. Here even its density within a cone depends on
the unknown shape.

\subsection{Concentration and multiplicity}\label{normalpart}
We first quantify what can be learned by testing the masses
of individual subspaces. In the next three sections and the
statements that follow, we work with origin-symmetric bodies.
Here $q$ is the dual index and $s$ is the chord index.
For the unified reduction in Section~\ref{sec:local} we will
use $q$ for the homogeneity of the integral under consideration.

Write $h_K$ and $\rho_K$ for the support and radial functions
of $K$ and $N_K$ for its almost everywhere defined outer unit
normal. If $w$ is even, nonnegative, locally integrable and
homogeneous of degree $q-n$, $q>0$, set
\begin{equation}\label{c-normal}
 \M_w(K)=\int_K w(x)\,dx,\qquad
 \C_w(K)=(N_K)_\#\big(\langle x,N_K(x)\rangle w(x)
                     \,d\HH^{n-1}|_{\partial K}\big).
\end{equation}
The total mass of $\C_w$ is $q\M_w(K)$ by radial integration.
Write $\sigma(E)=\sigma(E\cap\Sph)$ for subspaces of the normal
space. When $w(x)=|x|^{q-n}$, $\C_w=n\widetilde C_q$ in the
convention of Huang, Lutwak, Yang and Zhang \cite{HLYZ}. In
particular, we use the unit sphere with its usual area measure
and no probability normalization in $\widetilde C_q$.

\begin{theorem}[The missing interval and the chord bound]\label{c-th:upper}
For every $q>n$ and every subspace $E$ of dimension $0<k<n$,
\begin{equation}\label{c-dualbound}
 \frac{\widetilde C_q(K,E)}{\widetilde C_q(K,\Sph)}
                   <\frac{k+q-n}{q}.
\end{equation}
For the cone chord measure $G_s$ of \cite{LXYZ}, for $s>n+1$,
\begin{equation}\label{c-chordbound}
 \frac{G_s(K,E)}{G_s(K,\Sph)}
                    <\frac{2k+s-n-1}{n+s-1}.
\end{equation}
For each $E$ both constants are suprema. Neither set of strict
bounds suffices for symmetric existence, even with just $n+1$
pairs of directions in general position.
\end{theorem}

Henk and Pollehn \cite[Theorems 1.7 and 1.11]{HP} proved
\eqref{c-dualbound} for $q\ge n+1$ and for all $q>2$ in the
plane. Their Proposition 1.8 gives sharpness for all $q>n$.
Their inequality (1.11) for moments of Minkowski combinations
fails in the remaining range. See also Eller and Henk \cite{EH}.
For the chord problem Liu, Lu and Sun \cite[Theorem 1.3]{LLS}
treated $1<s<n+1$. The upper indices in
Theorem~\ref{c-th:upper} concern increasing weights.

We also study how many bodies can give the same data.
For $p\ge0$ write
$d\widetilde C_{p,q}(K)=h_K^{-p}\,d\widetilde C_q(K)$.

\begin{theorem}[Many solutions above the dimension]\label{c-th:many}
For each $q>n$ there is a strictly positive smooth even density
on $\Sph$ giving at least $2^n-1$ distinct solutions to the
even dual Minkowski problem. The same density works for
$\widetilde C_{p,q}$ for all sufficiently small $p>0$.
For every $0<p<1$ and $q>n$ there is a strictly positive
smooth even density giving at least three distinct solutions
for $\widetilde C_{p,q}$.
\end{theorem}

Here the count is of bodies in fixed coordinates. Some solutions
are related by symmetries of the data. Xiong and Yang
\cite[Theorem 1.2 and Remark 4.2]{XY} proved nonuniqueness
for every $q>n$ with smooth positive data for $p=0$.
The new count comes from separate extrema indexed by nonempty
subsets of coordinates.

\section{A tail comparison for a single coordinate}\label{c-sec:tail}

The key estimate is a bound on how much mass can lie far above
a hyperplane in terms of the number of endpoints there. The
constant is the half-length of the central vertical chord.
In this section let $C\subset\R^k\times\R$ have projection
$D$ onto the first factor and write
\[
  C=\{(x,s):x\in D,\ g(x)\le s\le f(x)\},\qquad
  g(x)=-f(-x),\qquad H=f(0)>0.
\]
By concavity of $f$, $f(x)-g(x)\le2H$.

\begin{lemma}[Endpoint tails]\label{c-tails}
For almost every $y\ge0$ one has
\begin{equation}\label{c-tail}
 \vol_{k+1}\{(x,s)\in C:s>y\}
 \le H\int_D\big(\ii_{\{f(x)>y\}}+\ii_{\{g(x)>y\}}\big)\,dx.
\end{equation}
For every $\alpha>0$,
\begin{equation}\label{c-endpoint}
 \int_C |s|^\alpha\,dx\,ds
      <H\int_D \big(|f(x)|^\alpha+|g(x)|^\alpha\big)\,dx .
\end{equation}
\end{lemma}

\begin{proof}
First let $k=1$ and write $D=[-R,R]$. Reflect the base if needed
so that $f$ has a supporting line $H+cr$ at zero with $c\ge0$.
Columns strictly above $y$ contribute at most $2H$ apiece.
Columns crossing $y$ constitute an interval $[a,b]$ and it
suffices to prove
\begin{equation}\label{c-average}
        \frac1{b-a}\int_a^b f(r)\,dr\le H+y .
\end{equation}
Empty or singleton intervals contribute nothing. Levels with
a positive length of endpoints exactly at $y$ may be discarded.
If $a+b\le0$, the supporting line proves \eqref{c-average}.
Assume henceforth $a+b>0$, so $b>0$, $a>-R$ and $-b<a$.
We may also discard $y=H$.

If $y<H$, zero is interior to the slice and $a<0$.
Here $0<-a<b$. Concavity between $0$ and $b$ gives
$f(-a)>y$ and hence $g(a)<y$. The left endpoint must therefore
satisfy $f(a)=y$. Put $d=(H-y)/(-a)\ge c$.
Concavity on the left of $a$ and feasibility at $b$ give
\[
             -y\le f(-b)\le H-db .
\]
Thus $d(a+b)\le 2y$ and the supporting line gives
\eqref{c-average}. If $y>H$, feasibility forces $a>0$, and
$f(-b)\ge-y$ together with $f(0)=H>-y$ ensures
$g(a)<y$ (use $-b\le-a<0$ and $a<b$).
Again $f(a)=y$. Put $d=(y-H)/a>0$. Concavity through $0,a$
gives $f(r)\le H+dr$ both for $r\ge a$ and $r\le0$.
In particular $db\le H+y$, and averaging gives
\eqref{c-average}. This proves the planar estimate.

For $k>1$ take a supporting affine upper bound $H+\ell(x)$
for $f$ at zero. Choose orthonormal coordinates $x=(r,z)$
so that $\ell(x)=cr$, allowing any direction if $\ell=0$.
Then $|s-cr|\le H$ in $C$. Let
\[
 B(r,s)=\vol_{k-1}\{z:(r,z,s)\in C\}.
\]
Its positive superlevel sets in the $(r,s)$ plane are symmetric
convex sets by Brunn--Minkowski on fibers, and their central
vertical chords have half-length at most $H$. Apply the planar
estimate to the closed sets $\{B\ge t\}$ and integrate in $t>0$.
The maximal level and exceptional horizontal levels can be
ignored by Fubini. The left side becomes the left side of
\eqref{c-tail}.

To compare the endpoint counts, fix $r$ and a generic $y$.
The integral in $t$ of the number of endpoints above $y$ is
\[
       2\sup_{s>y}B(r,s)-B(r,y).
\]
Indeed each interval meeting $(y,\infty)$ has one upper
endpoint there, and a second endpoint there precisely if it
misses $y$. This identity holds for almost every $(r,y)$
by ignoring endpoints on the level. Now
$\sup_{s>y}B(r,s)\le\int\ii_{\{f(r,z)>y\}}\,dz$, integrating
over $(r,z)\in D$. Also $B(r,y)$ counts exactly the columns
crossing $y$, up to null sets. The last display is therefore
at most the endpoint count in the original columns over $r$.
This proves \eqref{c-tail}. The choice of the projection using
$\ell$ is what preserves the constant $H$.

Finally \eqref{c-tail} is strict whenever $y$ is sufficiently
close to $\max f$ from below, outside the exceptional levels.
Each nonempty tail has height at most $\max f-y<H$ and the set
of contributing columns has positive measure. Integrating
against $\alpha y^{\alpha-1}\,dy$ and using symmetry gives
\eqref{c-endpoint}.
\end{proof}

\section{Positive moments and two sharp rank inequalities}

\begin{proposition}\label{c-positive}
Let $\ell$ be a linear functional outside a $k$-dimensional
normal subspace $E$, $0<k<n$, and $w=|\ell|^\alpha$, $\alpha>0$.
Then
\begin{equation}\label{c-moment}
       \C_w(K,E)<(k+\alpha)\M_w(K).
\end{equation}
For nonzero $\ell\in E$ the non-strict inequality holds.
\end{proposition}

\begin{proof}
Identify the normal space with the dual of the ambient space.
Under an invertible linear change of variables, normal lines
transform by the inverse transpose, and the cone element
$\langle x,N_K\rangle\,d\HH^{n-1}$ gains the absolute determinant.
This follows by taking the volumes of cones to boundary patches.
Use coordinates $(x,s,z)$ with $x\in\R^k$ the measurements
in a basis of $E$, $s=\ell$ and $z\in\R^{n-k-1}$, cancelling
the common determinant. Thus we count exactly normals supported
in the $x$ coordinates.

First suppose $n=k+1$. The upper and lower graphs over the
interior of the projection have vertical normal components
different from zero. On each graph the support number at its
unit normal $N$ is at least $H|N_s|$, by the two points
$(0,\pm H)$. Since $|N_s|\,d\HH^k$ projects to $dx$, these
graphs contribute together at least the right side of
\eqref{c-endpoint}, strictly more than $\M_w(K)$.
The total is $(k+1+\alpha)\M_w(K)$, proving the assertion.

If $n>k+1$, let $B(x,s)$ denote the volume in $z$ of the
corresponding fiber of $K$. Write $D=\pi_x K$, and
$C_t=\{(x,s):B(x,s)\ge t\}$. By Brunn--Minkowski the
nontrivial levels are symmetric convex bodies apart from
a possible last level. The exact contribution of $E$ is
\begin{equation}\label{c-walls}
 \int_{\partial D}\langle x,N_D(x)\rangle
       \int_{\R}|s|^\alpha B(x,s)\,ds\,d\HH^{k-1}(x).
\end{equation}
Indeed this is the portion of the boundary on the cylinder
over $\partial D$. Every point there has an $x$-normal
supporting $K$, and a regular point has no other normal.
Conversely an $x$-normal forces $x\in\partial D$. Surface
area on the cylinder is product measure, which proves
\eqref{c-walls} even if some fibers collapse.
Insert the layer representation of $B$ into \eqref{c-walls}.
At each level the wall over $\partial D$ contributes at most
the total $x$-normal contribution of $C_t$, since
$\pi_x C_t\subseteq D$ and regular points on a common
supporting wall have the same normal. The case already proved
bounds this by $(k+\alpha)\M_{|s|^\alpha}(C_t)$ strictly.
Integration gives \eqref{c-moment}. Finally approximate a
functional in $E$ by ones outside $E$ and use uniform convergence
on the compact body and boundary.
\end{proof}

\subsection{Dual curvature and chord measures}

By rotation invariance $|x|^\alpha$ is a positive constant
times the spherical average of $|\langle v,x\rangle|^\alpha$.
Use Proposition~\ref{c-positive} with $\alpha=q-n$. Almost all
functionals are outside $E$, proving \eqref{c-dualbound}.

For chords set $\alpha=s-n-1>0$. Up to a constant depending
only on $s,n$, the chord integral is
\begin{equation}\label{c-double}
      J(K)=\int_{K\times K}|x-y|^\alpha\,dx\,dy .
\end{equation}
This follows by polar integration in $y-x$ and integrating
the two endpoints along a chord, or from \cite{LXYZ,LWZ}.
The cone chord measure divided by its total is the
logarithmic support variation of $J$ divided by $(2n+\alpha)J$,
by \cite[(1.19)--(1.20) and the chord variation formula]{LXYZ}.
Indeed, varying the two copies gives two identical boundary
integrals with weight $\int_K |x-y|^\alpha\,dy$.
Thus its mass fraction on $E$ is the cone mass fraction on
$E\oplus E$ of $K\times K$ with weight $|x-y|^\alpha$.
Apply Proposition~\ref{c-positive} in dimension $2n$ to the
functionals $\langle v,x-y\rangle$. These lie outside
$E\oplus E$ for almost every $v$. This proves \eqref{c-chordbound}.

For both bounds let $K_R=R B_E\times B_{E^\perp}$ with Euclidean
unit balls in the indicated spaces. Change variables to the
fixed product and divide the pulled-back weight by $R^\alpha$.
The weights converge uniformly to $|x_E|^\alpha$ or
$|x_E-y_E|^\alpha$. For the limiting weight the side walls
in the long directions contribute exactly $k+\alpha$ or
$2k+\alpha$ times the weighted integral, by homogeneity in
those directions. The limiting integrals are positive,
proving sharpness.

\subsection{Why the strict tests are insufficient}\label{c-sec:counter}

Use $m=1$ for dual curvature, $m=2$ for chords and let
$D=mn+\alpha$. The total variation before normalization is
$D$ times the integral over $K^m$ of $|x|^\alpha$ or
$|x-y|^\alpha$. For either problem take $n+1$ fixed pairs
of unit normals $\pm u_i$, any $n$ independent.
We use the following fact about degenerating solutions.

\begin{lemma}\label{c-thin}
For solutions with exactly these normal pairs, normalize their
circumradii to one. Along a sequence with
$h_{K_j}(u_i)\to0$ for some $i$, and with every listed support
number convergent, each vanishing pair has limiting mass fraction
$m/D$.
\end{lemma}
\begin{proof}
The normal support is that of ordinary surface area measure.
For chords the integrated boundary weight is strictly positive,
and for dual curvature the same holds on the boundary.
Hence the bodies are precisely the intersections of the
corresponding slabs. This uses the standard reconstruction
from surface area support, which also follows by intersecting
those halfspaces and applying Minkowski's first inequality
to the resulting enlargement.

Write $I$ for the indices with vanishing supports. Then
$0<r=|I|\le n-1$, since $n$ of these slabs would force the
circumradius to vanish. Choose linear coordinates
$(y,z)$, $y_i=\langle u_i,x\rangle$ for $i\in I$, with inverse
$x=Ay+Bz$. Put $h_i=h_{K_j}(u_i)$ and set $y_i=h_i t_i$.
In $(t,z)$ coordinates the bodies have $|t_i|\le1$ and the
other constraints tend to
\[
        |\langle u_l,Bz\rangle|\le h_l^\infty,\qquad l\notin I.
\]
They define a bounded body $P$ with interior in $\R^{n-r}$.
The transformed sets are uniformly bounded, and their indicators
converge almost everywhere to those of $[-1,1]^r\times P$.
The same is true on each face $t_i=\pm1$ with its own area
measure, since the surviving constraints have nonzero
$z$ components. The weights converge uniformly on bounded
sets to $|Bz|^\alpha$ or $|B(z-z')|^\alpha$, independent
of the $t$ coordinates.

The volume and cone integrals gain the same Jacobian per copy.
In the limit the two faces in coordinate $t_i$ contribute
exactly one copy of the full integral, since each has support
one and the interval has length two. Summing over the $m$
copies and dividing by the total gives $m/D$. The denominator
after removing the Jacobian has a positive limit.
\end{proof}

Assign the first pair mass $(m+\alpha)/D-\eps$, and each of
the remaining $n$ pairs mass $m(n-1)/(nD)+\eps/n$, equally
divided between signs. For all small $\eps>0$ every $k$-space
carries strictly less than $(mk+\alpha)/D$, by general position.
If there were solutions for a sequence $\eps\downarrow0$,
normalize and pass to a subsequence with convergent supports.
No limiting pair mass equals $m/D$, so Lemma~\ref{c-thin}
excludes collapse. The limit has interior and the normalized
measures converge to its normalized measure. For example,
use radial coordinates on each copy and almost everywhere
convergence of normals at regular limit points. The limit
attains the strict line bound, a contradiction. This finishes
Theorem~\ref{c-th:upper}.

\section{Symmetry breaking and the number of solutions}\label{c-sec:multi}

We prove Theorem~\ref{c-th:many}. The first construction also
applies to the chord problem above its upper critical index.

\subsection{The variational argument}

Let $J$ be either the dual integral or \eqref{c-double} with
$\alpha>0$ and degree $D=mn+\alpha$. Denote its logarithmic
support variation by $S_J(K)$, of mass $DJ(K)$. For an even
probability $P$ put
\[
  L_p(K,P)=
  \begin{cases}
     (\int h_K^p\,dP)^{1/p}, &p>0,\\
     \exp\int\log h_K\,dP, &p=0,
  \end{cases}
  \qquad
  \Phi_p(K,P)=J(K)/L_p(K,P)^D .
\]
This objective is invariant under dilation.

We record the variation used here and later. For a positive
continuous function $h$ on the sphere set
$[h]=\{x:\langle u,x\rangle\le h(u)\ \text{for all }u\}$.
If $K_t=[h_K e^{t z}]$ for continuous even $z$, then
\begin{equation}\label{c-var}
    \left.\frac{d}{dt}\right|_{0}\M_w(K_t)
                      =\int z\,d\C_w(K).
\end{equation}
Indeed, for almost every radial direction $v$ the minimum of
$h_K(u)/\langle u,v\rangle$ over positive denominators has
unique minimizer $N_K(\rho_K(v)v)$. Taking the first derivative
of the log minimum gives $z$ there. The difference quotients
are bounded by $\|z\|_\infty$, and
$\M_w(K)=q^{-1}\int_{\Sph}\rho_K^q w\,dv$.
Dominated convergence proves \eqref{c-var}, also for locally
integrable singular homogeneous weights.
For \eqref{c-double} vary the radial limits in the two copies
successively. Uniform continuity of the kernel on a common
compact set gives the sum of the two first variations.

Let a finite orthogonal group preserve $P$ and $J$.
At a local maximum among invariant bodies, varying by
invariant $z$ and using $h_{K_t}\le h_K e^{tz}$ gives
\begin{equation}\label{c-station}
   \frac{dS_J(K)}{DJ(K)}
      = \frac{h_K^p\,dP}{\int h_K^p\,dP}.
\end{equation}
In detail, replacing actual supports by the prescribed upper
bounds in $L_p$ can only decrease the quotient. Equality at
zero permits differentiation in both directions. Averaging
tests over the group and the two signs gives the measure
identity since both sides are invariant. Thus
$h_K^{-p}dS_J(K)$ is proportional to $P$. As $D>p$ in this
section, a dilation of each maximizer gives the very same
prescribed measure, including any fixed choice of normalization
such as $\widetilde C_{p,q}$ or $G_s$.

For a fixed smooth strictly positive $P$ all the maxima on
closed symmetry and width-order classes used below exist.
Normalize the circumradius to one. Then $h_K\ge|\langle
v,\cdot\rangle|$ for some unit $v$ and $h_K\le1$.
Integrability of $\log|\langle v,\cdot\rangle|$ against spherical
area uniformly in $v$ bounds $L_0$ away from zero, hence also
$L_p$ for $p>0$. On a lower-dimensional limit the numerator
tends to zero. Compactness and continuity at bodies with
interior now suffice. For fixed $p>0$ and atomic spanning $P$
the same reasoning applies using
$\min_v\int|\langle v,u\rangle|^p dP(u)>0$ over unit $v$.
This last compactness argument is uniform under weak convergence
to any spanning $P$, since the functions of $u$ indexed by $v$
are uniformly equicontinuous.

\subsection{One solution for each nonempty coordinate subset}

Let $P_0$ give mass $1/n$ to each pair of coordinate normals.
For every nonempty proper subset $A$ of the coordinates take
the group generated by sign changes and permutations within
$A$ and $A^c$. In its invariant class impose
\[
          h_K(e_i)\ge h_K(e_j)\qquad(i\in A,\ j\notin A).
\]
Within a block these supports are equal. If the two block
widths tie at $r$, the body lies in $r[-1,1]^n$ and contains
$r\,\operatorname{conv}\{\pm e_i\}$ by sign symmetry. Hence
for \emph{every} probability $P$ and $p\ge0$,
\begin{equation}\label{c-tie}
          \Phi_p(K,P)\le n^{D/2}J([-1,1]^n)=:B_*.
\end{equation}
The box of radii $R$ on $A$ and one elsewhere has
$L_0=R^{|A|/n}$ for $P_0$. Its $J$ is asymptotic to a positive
constant times $R^{m|A|+\alpha}$ as in the sharpness example.
Thus its quotient grows as $R^{\alpha(1-|A|/n)}$.

Choose finite boxes beating \eqref{c-tie} strictly for all
these finitely many ordered partitions. Replace $P_0$ by one
smooth strictly positive probability $P$ invariant under all
signed permutations and sufficiently close weakly. For instance
use densities proportional to $\sum_i\cosh(Tu_i)$ for large
$T$. The finitely many strict comparisons persist, and persist
also for $0\le p<\delta$ with some $\delta>0$ by continuity at
each fixed box. Consequently each constrained maximum has a
strict gap in its widths. The order constraint is locally
inactive, so \eqref{c-station} applies. The set of maximally wide
coordinates is exactly $A$, which is unchanged by dilation.

A last maximum among all signed-permutation invariant bodies
gives the full set of coordinates. We obtain $2^n-1$ distinct
solutions for the same $P$. This argument works for both
$\widetilde C_{p,q}$, $q>n$, and $h_K^{-p}G_s(K)$, $s>n+1$.
In particular it includes the ordinary cone chord problem.

\subsection{Three solutions for every positive \texorpdfstring{$p<1$}{p below one}}\label{c-sec:three}

Fix $q=n+\alpha$, $\alpha>0$, and $0<p<1$.
The thin parallelogram mechanism for the failure of planar
$L_p$ interpolation appears in Tao \cite[Theorem 4.2]{Tao}.
Here we use it to create a strict gap between two maximization
problems in any dimension.

Let $T_\eps$ have columns $e_1+\eps e_2,e_1-\eps e_2$,
and $\eps e_j$ for $3\le j\le n$, $\eps>0$.
Let $v_i$ be the rows of $T_\eps^{-1}$. On the unit directions
$\pm v_i/|v_i|$ put pair masses proportional to $|v_i|^p$.
This probability $P_\eps$ is invariant under reflection $R$
in the second coordinate. The reflection interchanges the first
two slab coordinates. For $a_i=h_K(v_i)$ one has
\[
  K\subseteq T_\eps\prod_i[-a_i,a_i],\qquad
  L_p(K,P_\eps)^p=\frac{\sum_i a_i^p}{\sum_i |v_i|^p}.
\]
Enlarging to the parallelotope preserves the cost and preserves
reflection invariance if present. Its numerator increases
strictly under proper enlargement. Normalize $\sum_i a_i^p=1$.
After dropping a common determinant the numerator becomes
\[
  \int_{\prod[-a_i,a_i]} |T_\eps t|^\alpha\,dt
   \ \longrightarrow\
   \frac{2\big((a_1+a_2)^{\alpha+2}
                    -|a_1-a_2|^{\alpha+2}\big)}
        {(\alpha+1)(\alpha+2)}
             \prod_{j=3}^n (2a_j).
\]
Convergence is uniform on the closed parameter set by uniform
convergence of the integrands on the unit cube. The right side
is obtained by two integrations. A maximum subject to $a_1=a_2$
has every coordinate positive. At such a point put
$a_1=a(1+t)^{1/p}$, $a_2=a(1-t)^{1/p}$, holding the remaining
coordinates fixed. The sum constraint is unchanged. The power
of the sum gains a strictly positive quadratic term because
$1/p>1$, whereas the subtracted power of the difference is
$O(|t|^{2+\alpha})$. The unrestricted maximum is strictly larger.

For small fixed $\eps>0$ the strict gap persists. Replace
$P_\eps$ by a smooth strictly positive even $R$-invariant
approximation. The two maxima converge to their atomic values
by the compactness argument after \eqref{c-station} and comparison
with fixed maximizers. Choose an approximation retaining the gap.
One unrestricted maximizer, its distinct reflection, and a
reflection-invariant maximizer give three solutions by
\eqref{c-station}. The two reflected shapes cannot be dilates,
since $R^2$ is the identity. This proves Theorem~\ref{c-th:many}.

\section{Two initial values in the plane}\label{sec:plane}

For this section use \eqref{dc} with $n=2$. Prescribe
$\eta=(N_K\circ(\rho_K\,\mathrm{id}))_\#(\rho_K^q\dd\theta)$
in radial coordinates, so $\eta=2\widetilde C_q$.
One may take $\eta=P$ by choosing scale.
In normal angle $\theta$, let $v=(\cos\theta,\sin\theta)$,
$\tau=v'$, and put
\[
 g(t)=\int_0^t(1+z^2)^{(q-2)/2}\,dz,\quad
 u=\log h,\qquad p=h^q g(h'_+/h).
\]
Choose a non-atomic starting angle for $\eta$. Run for $T=2\pi$
or, in the symmetric problem, for $T=\pi$ with the restriction
of the even measure to that interval, keeping its original mass.

\begin{theorem}[Return map]\label{th:flow}
All solutions with this normalization are in bijection with the
fixed points of the following two-dimensional time-$T$ map $R$:
\begin{equation}\label{ode}
 du=t\dd\theta,\qquad dp=(qtp-e^{qu}(1+t^2)^{q/2})\dd\theta+d\eta,
 \qquad t=g^{-1}(p e^{-qu}).
\end{equation}
Use right-continuous representatives. The domain of finite
trajectories is open, $R$ is smooth there and $\det DR=1$.
In particular a nondegenerate fixed point has index
$\operatorname{sign}(2-\operatorname{tr}DR)$.
\end{theorem}
\begin{proof}
Write $y=h'_+$. The support criterion is $dy+h\dd\theta\ge0$,
with $h$ positive and periodic \cite{Sch}. The face with normal
$v$ runs from $hv+y_-\tau$ to $hv+y\tau$. On the continuous
part the boundary element in this parametrization is
$(dy+h\dd\theta)_c$. Indeed the vector differential of
$hv+y\tau$ is $\tau(dy+h\dd\theta)$, with straight segments
inserted at the jumps. Radial change of variables gives
\[
 d\eta_c=h(h^2+y^2)^{(q-2)/2}(dy+h\dd\theta)_c,\qquad
 \eta\{\theta\}=h^q[g(y/h)-g(y_-/h)] .
\]
This follows also by multiplying the arclength element by
$\langle x,v\rangle |x|^{q-2}$ and integrating the segment.
The continuous chain rule for functions of bounded variation,
applied to $h^qg(y/h)$, gives \eqref{ode}. In reverse, subtract
the cumulative mass from $p$. The resulting ordinary system has
measurable time dependence and locally bounded smooth state
derivatives of all orders, uniformly on compact sets.
A finite solution has $y=ht$ of bounded variation and $h'=y$
almost everywhere. The same identities give
$dy+h\dd\theta\ge0$, including at jumps. Periodicity gives
a support function on the circle, repeated twice in the
half-period case. This proves both implications even for
singular continuous data.

The integral equation after subtraction gives smooth dependence
on initial values by differentiation and Gronwall's inequality.
At fixed $p$, $\partial_u t=-qt'_* g(t)$ where
$t'_*=1/g'(t)$. The $p$ derivative of the second drift is
$qg(t)/g'(t)$, which cancels this derivative. Liouville's formula
gives the determinant assertion. Atoms act by translations of $p$.
\end{proof}

For a smooth parameter family of maps write $F=R_\lambda-I$.
At a fixed point with
$\operatorname{rank}D_xF=1$, take a kernel vector $k$ and
a left null vector $\ell$. If
$\ell F_\lambda\ne0$ and $\ell D_x^2F[k,k]\ne0$, one obtains
a fold. Indeed, solve the range equation by the implicit
function theorem. The remaining scalar equation has zero first
and nonzero second kernel derivative and nonzero parameter
derivative. Its two regular roots have opposite indices.
For finite data the intervening flow just rotates $(h,y)$
according to $h'=y$, $y'=-h$. Positivity of $h$ is required
throughout each arc.

\subsection{An exact bifurcation diagram at degree zero}

Take $q=4$, $s=1/10$ in this subsection only. Use three pairs
with representatives $(1,0),(s,1),(-s,1)$, normalized to unit
length, of respective total masses $b,(1-b)/2,(1-b)/2$.
Count centrally symmetric solutions in fixed coordinates.

\begin{theorem}\label{th:diagram}
Let $c=s(1+s^2)$ and define
\begin{align*}
 D(r)&=\frac{c+3s^2r-3r^3}{c+(1+4s^2)r},\\
 W(r,x)&=\frac{3r(1+s^2x)+r^3}
 {4r^3+6sr^2+4(1+s^2)r+c-6sr^2x-cx^2},\\
 Z(r)&=W(r,0),\qquad Y(r)=W(r,D(r)).
\end{align*}
Write $r_*$ for the positive zero of $D$. For every $0<b<1$
the exact number is
\begin{equation}\label{branches}
 \#\{r>0:Z(r)=b\}+2\#\{0<r<r_*:Y(r)=b\}.
\end{equation}
$Z$ increases, decreases and increases on three successive
intervals separated by $r_1\in(.239,.240)$ and $r_2\in(26,27)$.
It starts at zero and tends to $1/4$. The function $Y$ increases
from $1/2$ to its maximum at $r_0\in(.203,.204)$ and then decreases
to $Z(r_*)$. Put
\[
 b_*=Z(r_*)\simeq .62381,\qquad b_Z=Z(r_1)\simeq .63236,
 \qquad b_Y=Y(r_0)\simeq .64086 .
\]
In the entire interval $1/2<b<1$ the degree of
the paired problem is zero. The counts there are
\[
\begin{array}{c|ccccccc}
 b&(\tfrac12,b_*)&b_*&(b_*,b_Z)&b_Z&(b_Z,b_Y)&b_Y&(b_Y,1)\\ \hline
 \#&4&4&6&5&4&2&0 .
\end{array}
\]
\end{theorem}

\begin{proof}
The density multiplying arclength is strictly positive, so
finite normal support forces a polygon with exactly these sides.
Rescale the first strip to width two. All such polygons are
\[
 |x|\le1,\qquad |y\pm sx|\le h\pm sd,\qquad
 h=s+r,\quad r>0,\quad |d|<1 .
\]
Indeed the upper graph is $h-s|x-d|$, the lower graph its
central reflection. The sides at $\pm1$ have length $2r$ when
both slanted pieces occur. Up to the same factor two the three
masses are
\[
 V=2r(1+s^2d^2+r^2/3),\quad
 A(d)=(h+sd)\int_d^1[x^2+(h+sd-sx)^2]\,dx,\quad A(-d).
\]
The normal length cancels the slope factor in arclength.
Integration gives
\[
 A(d)-A(-d)=\tfrac{2d}{3}
 [c+3s^2r-3r^3-(c+(1+4s^2)r)d^2].
\]
Also $V/(V+A(d)+A(-d))=W(r,d^2)$. This proves
\eqref{branches}, since $D(r)<1$ for $r>0$ and its numerator
has just one positive root, in $(.333,.334)$.

For reproducibility, the sign polynomial of $Z'$ is
$600r^4-15920r^3-1497r^2+303$. It changes sign on each of
the two stated brackets and has at most two positive roots by
Descartes' rule. To check $Y'$ with small expressions, write
$Y=U_0/(2V_0)$, where
\begin{align*}
 U_0&=(1040r+101)(95000r^3+10100r^2+312090r+30603),\\
 V_0&=48150000r^5+225410000r^4+74437000r^3\\
    &\hspace{20mm}+226644000r^2+47893695r+3090903.
\end{align*}
The signs of $U_0'V_0-U_0V_0'$ in ascending powers are
$+,+,+,-,-,-,-,-,-$, and its signs at $.203,.204$ are $+,-$.
Thus all three extrema are simple folds in the indicated
branches. At $r_*$ the factor $d(D(r)-d^2)$ gives a pitchfork:
$D'(r_*)<0$ and both $Z',Y'$ are strictly negative there.
The ordering follows from $r_1<r_*<r_2$, $Z(.33)>.62$
and $Y(r_1)>Z(r_1)$ (the latter also follows by inspection
of $W$). In particular $b_*>.62$ by substitution on
$(.333,.334)$. Counting the monotone pieces gives the table.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=25cm,y=54cm,font=\small]
\begin{scope}
\clip (.08,.595) rectangle (.46,.647);
\foreach \level in {.623807,.632359,.640856}
 \draw[gray!50,dashed] (.08,\level)--(.46,\level);
\draw[ink,very thick] plot[smooth] coordinates {
(.10,.584466)(.12,.601525)(.14,.613263)(.16,.621318)
(.18,.626696)(.20,.630052)(.22,.631833)(.23962,.632359)
(.26,.631861)(.28,.630521)(.3,.628475)(.32,.625834)
(.33322,.623807)(.34,.622689)(.36,.619115)(.38,.615175)
(.4,.610923)(.42,.606406)(.44,.601664)(.46,.596734)};
\draw[accent,very thick] plot[smooth] coordinates {
(.06,.593395)(.08,.609049)(.1,.620433)(.12,.628603)
(.14,.634283)(.16,.637985)(.18,.640079)(.20314,.640856)
(.22,.640487)(.24,.639177)(.26,.637047)(.28,.634203)
(.3,.630737)(.32,.626726)(.33322,.623807)};
\end{scope}
\draw[->] (.08,.595)--(.47,.595) node[right]{$r$};
\draw[->] (.08,.595)--(.08,.649) node[above]{$b$};
\foreach \x in {.1,.2,.3,.4}
 \draw (\x,.595)--(\x,.594) node[below]{$\x$};
\foreach \x/\lab in {.623807/b_*,.632359/b_Z,.640856/b_Y}
 \node[left] at (.08,\x) {$\lab$};
\fill[accent] (.20314,.640856) circle (1.8pt);
\fill[ink] (.23962,.632359) circle (1.8pt);
\fill[ink] (.33322,.623807) circle (1.8pt);
\node[accent] at (.283,.642) {$Y$ (two)};
\node[ink] at (.235,.626) {$Z$ (one)};
\end{tikzpicture}
\caption{A detail of the branches. Each intersection with the
green curve gives two reflected polygons up to the junction,
which is counted only on the blue curve.}
\end{figure}

\paragraph{Degree in the example.}
For clarity, degree refers to the Brouwer degree of the
negative gradient of the log moment minus the prescribed
linear form in log widths modulo a common shift. In the plane
the paired degree formula of \cite{degree} is $1-H$ when no
pair has mass $1/q$, where $H$ counts pairs of mass exceeding
$1/q$. Here $H=1$ throughout $1/2<b<1$. The count of
individual preimages below is obtained directly by integration.

\section{A concavity estimate on small cones}\label{sec:local}

We now work simultaneously with the two inverse problems. Set
$m=1$ for dual curvature and $m=2$ for chords, $N=mn$,
$\alpha>0$, $q=N+\alpha$. Use
\[
 A(x)=x\quad(m=1),\qquad A(x,y)=x-y\quad(m=2),\qquad
 M(K)=\int_{K^m}|AX|^\alpha\,dX .
\]
For chords $s=n+1+\alpha$ and $q=n+s-1$.
The cone chord measure $G_s$ divided by its total is the
logarithmic support variation of $M$ divided by $qM$. Indeed
the chord integral is a constant multiple of $M$ by integrating
over pairs of points on lines, and the normalization is
\cite[(1.19)--(1.20), (1.23)]{LXYZ}. Equivalently, on each
copy the boundary integrand uses
$\int_K|x-y|^\alpha\dd y$. Both copies contribute equally.

For an $n$ by $n$ nonzero matrix $B$ put
$M_B(K)=\int_{K^m}|BAX|^\alpha\dd X$. We will even use
singular $B$. For $z\in C(\Sph)$ define
\[
 K_z=\{x:\langle x,v\rangle\le e^{z(v)}\ \text{for all }v\in\Sph\}.
\]
It contains $\B^n$ and lies in $e^\ell\B^n$ for $0\le z\le\ell$,
where $\B^n$ is the Euclidean unit ball. Write $v^{(i)}$
for $v$ placed in block $i$ and zeros elsewhere. In any
orthonormal coordinates in $\R^N$, use the faces of the cube
$[-1,1]^N$ as charts. A point $d(x)$ has one fixed component
$\pm1$ and remaining coordinates $x\in[-1,1]^{N-1}$.
Transform face and block vectors into the same frame. Put
\begin{equation}\label{fz}
 f_z(x)=-\log\max_{i,v}(\langle d(x),v^{(i)}\rangle)_+e^{-z(v)}.
\end{equation}
Thus $e^{f_z(x)}d(x)$ lies on the boundary of $K_z^m$.
Choose axes diagonalizing $(BA)^T BA$. Cut each face along
the coordinate sign boundaries and then into cubes of diameter
at most $\delta$. Write $Q_j$ for these cubes and define
\begin{equation}\label{vols}
 V_j(z)=\int_{Q_j}|BA d(x)|^\alpha e^{q f_z(x)}\,dx,\qquad
 J_j=\log V_j,\qquad \sum_{j=1}^J V_j=qM_B(K_z).
\end{equation}
The last equality uses $X=t d(x)$ with Jacobian $t^{N-1}$.
All $V_j$ are positive since $BA\ne0$. Let
\begin{equation}\label{constants}
 C=2\sqrt m\, e^\ell,\qquad
 \eps=\tfrac12\delta(2C+C^2\delta)\,2^{q-1}e^{qC\delta}.
\end{equation}
Take $q\eps\le1/2$. For instance bisect each free unit interval
repeatedly until this holds with $\delta$ equal to the cube
diameter. The number of cubes is then
$2N(2\cdot 2^k)^{N-1}$ after $k$ bisections.

\begin{theorem}[Angular concavity]\label{th:concave}
On the entire box $0\le z\le\ell$, each $J_j$ is concave.
If equality holds at one interior interpolation time for the
chord joining $z_0,z_1$, then $f_{z_1}-f_{z_0}$ is constant
on $Q_j$. Consequently equality on every cube implies
$K_{z_1}$ is a dilation of $K_{z_0}$.
\end{theorem}
\begin{proof}
Let $z_t=(1-t)z_0+tz_1$, $a=z_1-z_0$. Approximate \eqref{fz}
by the negative logarithm of the $k$-norm of its maximand
for the probability law uniform on blocks and on the sphere.
In this proof $k>2$ tends to infinity independently of the
mesh. Write this approximation as $f$. Convergence is uniform
in $(x,t)$ by compactness, continuity and monotonicity of the
norms. The maximum is at least $e^{-\ell}/\sqrt m$ because
one block of $d$ has length at least $1/\sqrt m$.

Use expectation with density proportional to the $k$th power
of the maximand. For a unit spatial derivative $\partial_s$
let $b=(\partial_s\langle d,v^{(i)}\rangle)/
\langle d,v^{(i)}\rangle$ on the positive part. Direct
differentiation gives
\[
 f_t=\E a,\quad f_s=-\E b,\quad f_{tt}=-k\Var a,\quad
 f_{ss}=\E b^2-k\Var b,\quad f_{st}=k\Cov(a,b).
\]
Indeed the denominator at zero is harmless after multiplying
by the $k$th power. By H\"older, $\E b^2$ is bounded by the
inverse square of the $k$-norm since
$e^{-z_t}|\partial_s\langle d,v^{(i)}\rangle|\le1$.
For all sufficiently large $k$ it follows that
\begin{equation}\label{mixed}
 |\nabla_x f|\le C,\qquad
 |f_{st}|^2\le(C^2-f_{ss})(-f_{tt}).
\end{equation}
For $x,y$ in one cube, integrate along their segment
$x_u=(1-u)x+uy$. Cauchy--Schwarz and the endpoint bound on
$f_s$ give
\begin{equation}\label{segment}
 |f_t(x)-f_t(y)|^2\le
 \delta(2C+C^2\delta)\int_0^1(-f_{tt})(x_u)\,du .
\end{equation}

Let $\nu$ be the probability on this cube with density
proportional to $|BA d|^\alpha e^{qf}$. For independent
$x,y\sim\nu$, the law of $x_u$ is bounded by
$2^{q-1}e^{qC\delta}\nu$. In fact, for $u\le1/2$ fix $y$.
The inverse Jacobian is $(1-u)^{-(N-1)}$. Signs agree in
the diagonalizing coordinates, hence
$|BA d(x_u)|\ge(1-u)|BA d(x)|$. The exponential ratio is
bounded by \eqref{mixed}. Exchange $x,y$ for the other half.
This argument is uniform down to rank one. Averaging
\eqref{segment} proves
\[
 \Var_\nu f_t\le\eps\,\E_\nu(-f_{tt}),\qquad
 J_{j,k}''=q\E_\nu f_{tt}+q^2\Var_\nu f_t
 \le-\frac{q}{2\eps}\Var_\nu f_t ,
\]
where $J_{j,k}$ uses the approximating $f$.
The limit is concave.

For the equality assertion, equality at one interior time
forces affinity on the interval. Integrate the last inequality
against a nonnegative smooth test function equal to one on
$[\eta,1-\eta]\subset(0,1)$ and supported in $(0,1)$.
Uniform convergence and integration by parts make the integral
of the variance there tend to zero. The measures $\nu$ dominate
a fixed positive multiple of the probability proportional to
$|BA d|^\alpha$ on the cube, since $f$ is uniformly bounded.
Cauchy--Schwarz in time therefore makes
$f_{z_{1-\eta}}-f_{z_\eta}$ constant almost everywhere for this
fixed probability. It has full support. Pass to $\eta=0$ by
continuity. On adjacent cubes the constants agree by continuity
of the ratio of radial functions, including across chart seams.
The sphere is connected and a product determines its factors.
\end{proof}

\section{A test using only values of concave programs}\label{sec:criterion}

Write $P_{B,K}$ for the probability obtained by taking the
weighted cone measure on $K^m$ with weight $|BAX|^\alpha$
and reading a boundary normal in its unique nonzero block.
The exceptional set of simultaneous boundary hits has zero
surface measure. At $B=I$ this is the target map for the
respective problem. We will apply the test to a probability
$\mu$ in the reference coordinates. In the symmetric version
use even $\mu$ and only even $z$.

\begin{lemma}[First variation]\label{lem:variation}
For $z=\log h_K$ and every continuous $\psi$,
\begin{equation}\label{var}
 \left.\frac{d}{dt}\right|_{0}\log\sum_j V_j(z+t\psi)
       =q\int\psi\dd P_{B,K}.
\end{equation}
The same formula for $J_j$ uses the conditional normal law
from cube $j$. For any $z$ the derivative with the active
normal exists almost everywhere in the radial variable.
\end{lemma}
\begin{proof}
At almost every ray the boundary has a unique normal, by
regularity almost everywhere and radial projection. The
maximizing block and direction in \eqref{fz} must give that
normal. The derivative of $f$ in the imposed variation is the
value of $\psi$ there, by compactness of the maximizing set.
Difference quotients are bounded by $\|\psi\|_\infty$.
Integration gives the formulas. The underlying radial weight
is exactly the cone weight by the change of variables in
\eqref{vols}.
\end{proof}

Set $\ell=L+1$ and fix the same mesh \eqref{constants} for both
box sizes $l=L,\ell$. Let $\Delta$ be the closed probability
simplex on the $J$ cubes. Use
\begin{equation}\label{profile}
 F_l(a)=\max_{0\le z\le l}
 \left\{\sum_j a_j J_j(z)-q\int z\dd\mu\right\},
 \qquad a\in\Delta .
\end{equation}
The dependence on $B,\mu$ is suppressed. A compact, strictly
interior part of the simplex is
\[
 A_\ell=\left\{a\in\Delta:
 a_j\ge e^{-q\ell} V_j(0)/\textstyle\sum_i V_i(0)\right\}.
\]
Define
\begin{align}
 H(a)&=\max_{b\in\Delta}
 \{F_\ell(a)-F_\ell(b)-\langle\log a,a-b\rangle\},\notag\\
 \D_L(B,\mu)&=\min_{a\in A_\ell}
 \{F_\ell(a)-F_L(a)+H(a)\}.\label{test}
\end{align}
Use $\D_L(P)=\D_L(I,P)$ in Theorem~\ref{th:main}.
The two gaps are nonnegative by box inclusion and by $b=a$.
In particular $H$ only asks if the affine function with
slope $\log a$ through $(a,F_\ell(a))$ lies below $F_\ell$.

\begin{proposition}[Computing the inputs of the test]\label{prop:profiles}
The functions $F_l$ are finite, continuous and convex on
$\Delta$ and continuously differentiable in its relative
interior. There the maximizing body is unique up to scale.
For an atomic law $\mu=\sum_i p_i\delta_{v_i}$, use in
\eqref{vols} the formula
\begin{equation}\label{program}
 e^{-f(x)}=\max\left\{e^{-l}\max_k|d_k(x)|,\
    \max_{k,i}e^{-z_i}\langle d_k(x),v_i\rangle_+\right\}.
\end{equation}
Here $d_k$ denotes the $k$th $n$-dimensional block of $d$ in
the original coordinates. Maximize $\sum a_jJ_j-q\sum p_i z_i$
on $[0,l]^{\#\{i\}}$, tying antipodal variables in the even
case. This is a concave program with value $F_l(a)$.

For an arbitrary law replace every cell of a finite Borel
partition of the normal sphere of diameter at most $\gamma$
by its mass at a representative point, respecting symmetry
when required. The resulting errors satisfy
\begin{equation}\label{error}
 |\Delta F_l|\le qe^l\gamma,\qquad
 |\Delta\D_L|\le 4qe^\ell\gamma .
\end{equation}
\end{proposition}
\begin{proof}
Replace $z$ by $\log h_{K_z}\le z$ without changing the body.
The objective can only increase. These actual supports form
a compact family, since $1\le h\le e^l$ and $h$ is
$e^l$-Lipschitz. Thus the maximum exists and the value is
a maximum of affine functions of $a$ with bounded coefficients.
For positive $a$ two maximizers give equality for every
$J_j$ at their midpoint by Theorem~\ref{th:concave}.
Dilations add the same scalar to every $J_j$. For $\sum u_j=0$
the derivative is consequently
\begin{equation}\label{envelope}
 dF_l(a)[u]=\sum_j u_j J_j(z_a)
\end{equation}
at any maximizer $z_a$. Indeed the corresponding linear
forms at maximizers before and after the increment bound the
difference quotient. Compactness makes their restrictions to
the tangent space converge to the same limit. It gives
continuity of this derivative as well.

For atomic data, retaining the sampled constraints and the
ball of radius $e^l$ can only enlarge the body at fixed costs.
Conversely take actual supports of this intersection. All
sampled costs can only decrease. This proves \eqref{program}.
The preceding concavity proof applies to the maximum there
by using a mixture of the uniform law with fixed height $l$
and the finite constraints with variable heights in the
$k$-norm approximation. Finally $\log h$ is $e^l$-Lipschitz
on the compact family. Transporting mass by at most $\gamma$
proves \eqref{error} by comparing the same competitors, then
the four values in \eqref{test}.
\end{proof}

\paragraph{A formulation entirely in scalar data.}
For clarity, one can take regular refinements of the cube
charts for the input law. Use integrals of the explicit
maximum in \eqref{program}, or ordinary Riemann sums tending
to them. They converge uniformly over the compact height box
for each finite input. Maxima over the height box and both
simplex extrema can be taken as limits over finite nets by
continuity. For example $A_\ell$ is an affine image of
$\Delta$ by adding its lower bounds to a rescaled simplex.
Thus \eqref{test} can be specified by a fixed sequence of
operations on numbers obtained from the input. No support
or curvature derived from a putative solution occurs in
these operations. In particular, if $P_i$ uses cells of diameter at
most $1/i$, the size-$L$ condition is equivalent to the
countable family of explicit inequalities
$\D_L(P_i)\le 4qe^\ell/i$ for every $i\ge1$ by \eqref{error}.
Integration before optimization preserves
concavity. An arbitrary quadrature at a fixed mesh need
not preserve it.

\begin{theorem}[Reconstruction]\label{th:recon}
For every nonzero $B$, the minimizing vectors with value
zero in \eqref{test} correspond bijectively to the solutions
of $P_{B,K}=\mu$ of aspect at most $e^L$, up to dilation.
The correspondence sends $K$ to its normalized vector of
$V_j$ and recovers $K$ from any optimizer of $F_L$ there.
\end{theorem}
\begin{proof}
For interior $a$, by convexity and \eqref{envelope},
\begin{equation}\label{match}
 H(a)=0\quad\Longleftrightarrow\quad
 a_j=\frac{V_j(z_a)}{\sum_i V_i(z_a)}
 \quad\text{for an optimizer of }F_\ell(a).
\end{equation}
Indeed a supporting slope must agree with the derivative
modulo a constant. If also $F_L=F_\ell$, an optimizer in the
smaller box is one in the larger. Replace it by actual log
support and add $1/2$ to this support to move strictly inside
the larger box. The objective and the ratios are invariant
under a common shift. At this point arbitrary variations are
allowed. By \eqref{match} the first variation of the weighted
sum of logs is the first variation of the log of the sum.
Lemma~\ref{lem:variation} now gives $P_{B,K}=\mu$.
Even tests suffice for two even measures.

Conversely, scale a solution to minimum support one and
take its normalized $V_j$ as $a$. The ball bounds show
$a\in A_\ell$. At its log support, \eqref{var} and
\eqref{match}'s ratio formula give zero derivative of the
objective in \eqref{profile} along every chord of the larger
box. Concavity makes this a global maximum in both boxes.
The same ratio identity then gives $H=0$.
Uniqueness for fixed $a$ follows from
Proposition~\ref{prop:profiles}.
\end{proof}

One consequence is that the solution set in a fixed chart,
with $\min h=1$, is homeomorphic to its set of zero witnesses.
Continuity in one direction follows from radial integration,
and in the other from compactness and uniqueness. In
particular different solutions of the same inverse problem
must differ in the masses of these predetermined cones.

\subsection{Stability once the cone masses are recorded}

The same variance bound gives a quantitative inverse estimate.
Use the diagonalizing frame of Section~\ref{sec:local} and
normalize $\|B\|_{\rm op}=1$. Let $W_1$ use Euclidean distance
on the unit sphere.

\begin{theorem}[Stability of reconstruction]\label{th:stable}
Fix $0<l\le\ell$ and a mesh as in \eqref{constants}.
Let $K_i$ be maximizing bodies in \eqref{profile} for
$(a^i,\mu_i)$, $i=0,1$, in the same chart, where
$a^i\in A_\ell$. Then
\begin{equation}\label{stable}
 \inf_{c\in\R}\|\log\rho_{K_1}-\log\rho_{K_0}-c\|_\infty
 \le C_1\big(W_1(\mu_0,\mu_1)+\|a^0-a^1\|_1\big)^{1/(q+1)} .
\end{equation}
The constant depends only on dimension, powers, $\ell$ and the
mesh. In particular it works for any two actual solutions in
the box, each with its own normal law and recorded cone masses.
\end{theorem}
\begin{proof}
Use actual log supports $z_i$ in the box, $z_t=(1-t)z_0+tz_1$,
$\psi=z_1-z_0$, $g=f_{z_1}-f_{z_0}$, and write $J_j'(t)$
for derivatives along this chord. Let $\omega_j$ be the
probability on $Q_j$ proportional to $|BA d|^\alpha$.
The variance estimate in Theorem~\ref{th:concave} yields
\begin{equation}\label{dergap}
 J_j'(0)-J_j'(1)\ge c_1\Var_{\omega_j}g .
\end{equation}
Indeed, for the smooth approximations the varying probability
dominates $c_2\omega_j$ since both radial bounds are uniform.
Integrate the estimate on $[0,1]$ and use convexity of variance
as a quadratic form on functions, applied to the time average
of $f_t$. Endpoint derivatives converge: at each regular ray
the probability on the constraints in the $k$-norm computation
concentrates on the unique maximizing normal. Boundedness by
$\|\psi\|_\infty$ then gives dominated convergence.

At the first maximum the forward derivative of the objective
is nonpositive, and at the second the derivative in the same
orientation is nonnegative. Subtracting gives
\begin{align*}
 \sum_j a^0_j(J_j'(0)-J_j'(1))
 &\le q\int\psi\dd(\mu_0-\mu_1)
       +\sum_j(a^1_j-a^0_j)J_j'(1)\\
 &\le 2qe^\ell W_1(\mu_0,\mu_1)+q\ell\|a^1-a^0\|_1 .
\end{align*}
The lower bounds for the $a_j^0$ are uniformly positive by
compactness of the normalized diagonal singular values in
the chosen frame. Finally, any intersected ball of sufficiently
small radius $r$ centered in $Q_j$ has $\omega_j$ mass at
least $c_3 r^{N-1+\alpha}$. It contains a subcube of side
comparable to $r$. In a coordinate of largest singular value
of $BA$ the absolute coordinate of $d$ is either one or at
least a constant times $r$ on half of that subcube.
Since $g$ has uniformly bounded Lipschitz constant, at an
extremum with deviation at least half the oscillation from
its mean one obtains
$\Var_{\omega_j}g\ge c_4(\operatorname{osc}_{Q_j}g)^{q+1}$.
Here one can choose the ball radius a fixed small multiple
of the oscillation, which is itself uniformly bounded.
Sum along adjacent cubes and use rays in the first block
to read off the ratio of the two single-body radial functions.
This proves \eqref{stable}.
\end{proof}

In particular the unrecorded shape can be recovered continuously
from finite input approximations at fixed positive cone weights.
The estimate leaves open sensitivity in determining the weights
themselves, as one expects at a fold.

\section{Linear normalization and the singular boundary}\label{sec:john}

Let $B=U\operatorname{diag}(\lambda_1,\dots,\lambda_n)$
with $U$ orthogonal, $0\le\lambda_i\le1$, $\max_i\lambda_i=1$.
For invertible $B$ put
\[
 T_B(v)=B^Tv/|B^Tv|,\qquad P_B=(T_B)_\#P .
\]
Then $BL$ in physical space solves the problem precisely when
$P_{B,L}=P_B$ in reference space. This follows by the
change of variables in $M$ and variation of
$h_{BL}(v)=|B^Tv|h_L(T_Bv)$. For clarity we use $K$ for
the reference body below. The cube frame is now fixed even
as $B$ varies. For $m=1$ take the standard frame and for
$m=2$ take $(x-y,x+y)/\sqrt2$ in block notation.

In the even problem set $L=\log\sqrt n$ and let $\Gamma(P)$
be the closure of the pairs $(B,P_B)$ for invertible $B$
as above, using weak convergence for probabilities. Define
\begin{equation}\label{det}
 \mathcal T(P)=
 \max\big(\{|\det B|:(B,\mu)\in\Gamma(P),\
                   \D_L(B,\mu)=0\}\cup\{0\}\big).
\end{equation}
\begin{theorem}\label{th:john}
An origin-symmetric solution exists exactly when
$\mathcal T(P)>0$. For fixed $n,m,\alpha$ the number of cone
weights needed is bounded independently of $P$ and of the
eccentricity of a solution.
\end{theorem}
\begin{proof}
The quantities $V_j$ on the compact support family are
jointly continuous and strictly positive even for singular
$B$ in this family. Formula \eqref{profile} is continuous in
$(B,\mu,a)$ by compactness. The lower bounds defining $A_\ell$
vary continuously, so \eqref{test} is continuous as well.
Hence the maximum exists. At a positive determinant the
graph is closed by continuity of $T_B$. Theorem~\ref{th:recon}
therefore gives a physical solution. Conversely, John's theorem
\cite{John} places a symmetric body between a centered
ellipsoid and its $\sqrt n$ multiple. Absorb the right
orthogonal factor of the ellipsoid map into the reference
body and a common scale into the physical dilation. This
gives the required chart with positive determinant.
\end{proof}

Equivalently one can minimize $\D_L(B,P_B)$ over
$\min_i\lambda_i\ge1/k$ for each integer $k$ and require at
least one zero minimum. The unrestricted problem uses the
identity chart and increasing $L$ in Theorem~\ref{th:recon},
since the center of the normalizing ellipsoid need not be
zero. This completes the proof of Theorem~\ref{th:main}.

\begin{theorem}[Loss of rank]\label{th:collapse}
Suppose $B_i\to B$ as above with $B_i$ invertible and
$B$ singular. Let $E=\ker B^T$, $d=\dim E$. Suppose
$P_i\to P$ weakly, $P_i(E)\to P(E)$ and
$(T_{B_i})_\# P_i\to\mu$. If $\D_L(B,\mu)=0$ then
\begin{equation}\label{wall}
 qP(E)=m d .
\end{equation}
In particular the conclusion holds for every singular zero
in \eqref{det}. If no proper nonzero subspace satisfies
\eqref{wall}, all symmetric solutions of the fixed problem,
normalized to maximum support one, form a compact family of
full-dimensional bodies.
\end{theorem}
\begin{proof}
Restrictions to $E$ converge weakly to the restriction of
$P$: each subsequential limit is dominated by $P$, supported
on $E$, and has its full mass there. Hence the complements
converge too. Pass to a subsequence so that $B_i^TE$ tends
to a $d$-plane $G$. On compact sets off $E$ the maps converge
uniformly to $T_B$, with image in $F=\im B^T$. The limiting
mass from outside $E$ is thus carried by $F$, and that from
$E$ by $G$.

By reconstruction $\mu=P_{B,K}$ for a full-dimensional $K$.
Its support spans. Indeed the boundary weight is positive
almost everywhere: for $m=1$ the intersection of the boundary
with $\ker B$ is radially null, and for $m=2$ the integrated
weight is strictly positive. Surface area normals span and
their closed support defines the body by its supporting
halfspaces \cite{Sch}. Thus $F+G=\R^n$, so $F,G$ are
complementary and $\mu(G)=P(E)$.

In the primal coordinates $x=x_F+x_G$ with
$x_F\in G^\perp,\ x_G\in F^\perp$, constraints from $F$ and
$G$ involve only their respective coordinates. Hence $K$
is a Cartesian product in these coordinates. Since
$F^\perp=\ker B$, dilating the $x_G$ factor by $e^t$ on all
copies changes $M_B$ by $e^{mdt}$. The logarithmic normal
variation is one on $G$ and zero on $F$, so its derivative
is $q\mu(G)$. Equivalently, integrate the divergence of the
linear projection $x\mapsto x_G$ in each copy. Its trace
is $d$, the weight is constant on its fibers and the boundary
flux is exactly the cone mass on $G$. This proves \eqref{wall}.
A sequence of symmetric solutions losing interior after
normalization would have a singular limiting John map.
Continuity of \eqref{test} would give a singular zero.
Ordinary compactness and continuity of the cone measures
under full-dimensional convergence finish the proof. The
latter follows also by radial convergence and convergence
of normals at regular limiting rays.
\end{proof}

The mass-convergence assumption at $E$ matters. Weak
convergence alone allows mass on moving directions to arrive
at $E$ at the same rate as a singular value vanishes.
The test \eqref{det} uses the closed graph of pairs for
precisely this reason.

\section{Bifurcation and the shape of the range}
\subsection{How many directions can lose concavity?}

The reduction has a differential consequence that does not
require isolated solutions. Consider the usual log moment
minus the linear data term, in any finite collection of log
support variations about a symmetric solution. Work in a
John chart as in Section~\ref{sec:john}, with the solution
strictly inside the larger box after scaling.
Use $a_j=V_j/\sum V_i$ at that solution.

\begin{proposition}\label{prop:index}
Whenever the second differential of the log moment exists
in the chosen variations, its positive index is at most
$J-1$, with $J$ bounded as in \eqref{constants} for
$\ell=1+\log\sqrt n$. The same bound holds for variations
of the log widths of any finite active slab system.
\end{proposition}
\begin{proof}
On a line of variation put $w_j=J_j'(0)$. These derivatives
exist by Lemma~\ref{lem:variation}. Concavity gives
$J_j(t)\le J_j(0)+tw_j$. Therefore
\[
 \log\sum V_j(t)-\log\sum V_j(0)
 \le \log\sum a_j e^{tw_j}.
\]
The two first derivatives agree. Thus the second differential
is bounded above by the quadratic form $\Var_a(w)$ of rank
at most $J-1$. For finite active slabs insert a redundant
ball constraint in the larger box and use \eqref{program}
locally. A change of physical coordinates adds fixed constants
to log supports and to log moment and composes directions
with a fixed sphere map, preserving the index.
\end{proof}

There is an exact local comparison where the inner problem
has an invertible Hessian. In finite log-width coordinates
modulo constants let $X$ have rows $D J_j$, and let
$H_0=-\sum a_j D^2J_j$. Assume $C^2$ dependence, all slabs
active, the truncating ball inactive, and $H_0>0$.
Then the full Hessian and that of the reduced function
$F_\ell(a)-\sum_j a_j\log a_j$ on the simplex tangent space
are respectively
\[
 -H_0+X^T(\operatorname{diag}a-aa^T)X,\qquad
 XH_0^{-1}X^T-\operatorname{diag}(1/a_j)\big|_{\sum u_j=0},
\]
where the restriction applies to the whole second form.
Indeed the implicit function theorem differentiates the
optimizer equation, and local stationarity is global
optimality by concavity. Both forms have identical positive
index and nullity by taking the two Schur complements of
\[
 \begin{pmatrix}
 -H_0&X^T\\ X&-\operatorname{diag}(1/a_j)
 \end{pmatrix}
\]
on the product with the simplex tangent space. The constrained
inverse of $\operatorname{diag}(1/a_j)$ is
$\operatorname{diag}a-aa^T$. This comparison indicates where
a fold can occur. The range test uses no Hessian assumption.

\subsection{The range has a curved, nonconvex boundary}\label{sec:curve}

The fold calculation can be used to rule out a class of
possible simpler answers to the range problem. Keep the
three pairs of Theorem~\ref{th:diagram} and allow the two
sloping masses to differ. They now have totals
$(1-b+w)/2$ and $(1-b-w)/2$.

\begin{theorem}\label{th:curved}
Near $(w,b)=(0,b_Y)$ the range for symmetric solutions is
exactly
\[
 b\le\max\{B_+(w),B_+(-w)\}
\]
for a real analytic function with $B_+(0)=b_Y$,
$B_+'(0)<0$ and $B_+''(0)<0$. In particular the range is
nonconvex. Even with the normals fixed, no finite Boolean
combination of linear mass inequalities describes it.
\end{theorem}
\begin{proof}
With $s=1/10$ and $c=s(1+s^2)$ put
\[
 H=c+3s^2r-3r^3,\quad J=c+(1+4s^2)r,\quad
 T=d(H-Jd^2),\quad N=3r(1+s^2d^2)+r^3 .
\]
Let $U$ be the denominator of $W(r,d^2)$.
The mass map is $b=N/U,\ w=T/U$ by the side integrals.
At the upper fold with $d>0$ we have $r=r_0$,
$d=\sqrt{H/J}$ and $w_d=-2H/U<0$. Thus $(r,w)$ are
analytic coordinates there. In these coordinates the
function $b$ at $w=0$ is $Y$, which has a nondegenerate
maximum. Maximizing locally in $r$ gives the analytic
function $B_+$. Its slope is
\[
 \lambda=B_+'(0)
   =-\frac{6rs^2d+b_Y(12sr^2d+4cd^3)}{2H}<0.
\]
To see strict curvature consider
$G=N-b_Y U-\lambda T$ with the two multipliers held fixed.
At this point $G$ and its first derivatives vanish. Its
second derivatives are
\begin{align*}
 G_{rr}&=6r-b_Y(24r+12s-12sd^2)+18\lambda rd,\\
 G_{dd}&=6rs^2+b_Y(12sr^2+12cd^2)+6\lambda Jd,\\
 G_{rd}&=6s^2d+24b_Ysrd-\lambda(3s^2-9r^2-3(1+4s^2)d^2).
\end{align*}
For explicit rational bounds, the derivative polynomial
$U_0'V_0-U_0V_0'$ of Section~\ref{sec:plane} has opposite signs at
$.20314,.20315$. Substitution gives
$.5121<d<.5124$, $.6405<b_Y<.6412$,
$-.351<\lambda<-.348$. The three displayed entries lie in
$(-3.2,-3.0)$, $(-.10,-.08)$ and $(-.24,-.19)$ respectively.
The Hessian is negative definite. At a critical point the
Hessian of $b-\lambda w$ is the Hessian of $G$ divided by
$U$, transformed by congruence in the new coordinates.
Its Schur complement gives $B_+''(0)<0$.

The negative-$d$ fold is obtained by reflection. These
are all preimages at $(0,b_Y)$ by \eqref{branches}. None
can enter from infinity near these data: Lemma~\ref{c-thin} excludes collapse since none of
the three masses equals $1/4$. Compactness therefore
excludes other branches in a neighborhood. Each fold fills
the region just below its maximum, which proves the local
description. For small $w>0$ the two upper boundary points
at $\pm w$ have equal heights strictly above $b_Y$.
Their midpoint is outside the range. On either side of zero
a strictly curved arc is present, whereas the boundary of
a finite Boolean combination of linear inequalities lies in
a finite union of lines.
\end{proof}

\section{Two extensions and limits of the criterion}

\subsection{Positive powers in the prescribed measure}
For $p>0$ prescribe the probability proportional to
$h_K^{-p}\dd P_K$, with $P_K$ denoting either normalized
measure. On the identity chart replace the linear penalty
in \eqref{profile} by
\[
 \frac{q}{p}\log\int e^{p z}\dd P .
\]
This is convex by H\"older, increasing, and changes by $qc$
on adding $c$ to $z$. Its derivative is $q$ times expectation
against the probability proportional to $e^{pz}\dd P$.
The proof of Theorem~\ref{th:recon} now gives exactly the
stated prescription. Compactness, uniqueness of the inner
body and the atomic program follow as before. Under a transport
of distance at most $\gamma$, actual log supports differ by at
most $e^l\gamma$ on coupled pairs, so the penalty changes by
at most $qe^l\gamma$. For the John chart push forward the
probability proportional to $|B^Tv|^p\dd P(v)$ by $T_B$.
This is the factor dictated by the transformation of support.
The assertion here concerns normalized measures. The
unnormalized measure scales by degree $q-p$, so at $p=q$
its total must be checked separately.

\subsection{The interpolation threshold}
We return to the dual index $q$ in the one-copy problem.
For the range $q\le n$ we use the following input from
\cite{rankpaper}, the logarithmic interpolation lemma in the
section on products of singular weights. For symmetric bodies
and weight $w$ a locally integrable product of inverse norm
powers of linear images, including the empty product,
\[
 \M_w([h_K^{1-t}h_L^t])\ge
             \M_w(K)^{1-t}\M_w(L)^t,\qquad 0<t<1 .
\]
This covers $w(x)=|x|^{q-n}$ in the indicated range.
The preceding supercritical results do not use this input.

For the Euclidean integral $M_q(K)=\int_K |x|^{q-n}dx$ define
$K+_{p,\lambda}L=[((1-\lambda)h_K^p+\lambda h_L^p)^{1/p}]$.

\begin{corollary}\label{c-transition}
Fix $0<p<1$. For every $q>0$ every even spanning probability
is the probability normalization of some $\widetilde C_{p,q}$.
The following properties are equivalent.
\begin{enumerate}
\item $q\le n$.
\item The normalized problem has a unique shape up to dilation
for every such probability.
\item For every pair of bodies and $0<\lambda<1$ one has
\[
  M_q(K+_{p,\lambda}L)^{p/q}\ge
          (1-\lambda) M_q(K)^{p/q}+\lambda M_q(L)^{p/q}.
\]
\end{enumerate}
In the valid range equality in the last display requires
dilates, and dilates give equality. For $p\ne q$ unnormalized
data fix the dilation as well. If $p=q$, dilation does not
change the measure.
\end{corollary}

\begin{proof}
The maximization leading to \eqref{c-station} works for $M_q$
at every $q>0$. Local integrability gives continuity along
degenerations by dominated convergence. The cost is bounded
below on circumradius-one bodies by spanning.

For $q\le n$ use just the inequality in the interpolation input above,
with no equality classification. Normalize both bodies to
$M_q=1$ by rescaling. If
$A=M_q(K)^{1/q}$, $B=M_q(L)^{1/q}$ and
$C^p=(1-\lambda)A^p+\lambda B^p$, the defining support data
divided by $C$ are the $p$-mean of the normalized supports
with parameter $\lambda B^p/C^p$. Bound this mean below by the
geometric mean, apply logarithmic interpolation and rescale.

For uniqueness, assume the interpolation inequality in item 3.
By \eqref{c-var} in $h^p$ coordinates, its tangent at $K$ yields
\begin{equation}\label{c-powerfirst}
 \left(\frac{M_q(L)}{M_q(K)}\right)^{p/q}
 \le\frac{\int h_L^p\,d\widetilde C_{p,q}(K)}
          {\int h_K^p\,d\widetilde C_{p,q}(K)} .
\end{equation}
Thus a solution maximizes $\Phi_p$ for its own probability
data. For $q\le n$ any two maximizing shapes can be scaled
to equal $M_q$ and equal cost. Interpolating logarithmically
preserves the lower bound on $M_q$ while decreasing the cost
strictly by the arithmetic-geometric mean inequality unless
the supports agree on the data. In that case reconstruction
from normal support gives the same body. For equality in item 3,
the normalized $p$-interpolant and log interpolant must coincide
by inclusion and positivity. At regular normals of this common
body both support bounds must be attained, since some constraint
in each description is active by compactness, and the supporting
normal is unique. Hence normalized endpoint supports agree
there. Both normalized bodies lie inside the common body by
reconstruction and have its mass. They coincide.

For $q>n$ Theorem~\ref{c-th:many} rules out item 2. In the
construction of Section~\ref{c-sec:three} the reflection-invariant
stationary body does not maximize $\Phi_p$ without symmetry.
This contradicts \eqref{c-powerfirst} and rules out item 3.
\end{proof}

\subsection{Finite decision at even integral excess}
\begin{proposition}\label{prop:algebra}
For $\alpha=q-mn$ a positive even integer and atomic input
with algebraic directions and weights, existence in both
problems is decidable by finite real algebraic operations
and order tests with quantifier elimination. The solution set
up to scale has a semialgebraic description, including all
degenerate branches. For a finite set of directions the
parameter space of positive masses admits a finite
semialgebraic partition on which the solution fibers have
constant semialgebraic homeomorphism type.
\end{proposition}
\begin{proof}
Use positive supports at the specified unit normals,
requiring that their positive hull is the whole space and
tying opposite supports in the symmetric case. Exact
realization forces a polytope with these facets by equivalence
to surface area measure. Fix one support to one. Each vertex
is obtained from an invertible subsystem of $n$ equalities.
Feasibility, coincidences and incidences are decided by
finitely many polynomial sign conditions. Triangulate the
faces on each resulting type, for example by barycentric
subdivision, and cone from zero to triangulate the body.
The boundary masses integrate support times a polynomial
over facet simplices for $m=1$, and over products of facet
and body simplices for $m=2$. Affine substitution reduces
these to monomial integrals on standard simplices times
algebraic Jacobians. Equate them to the specified fractions
of the positive total. This is a finite semialgebraic system.
Real quantifier elimination and semialgebraic triviality
\cite{BCR,Hardt} give the claims.
\end{proof}

The general criterion has a different scope. Its outer
variables have a uniform dimension bound for symmetric data
even when the support is infinite. Its value functions need
limits for general data. We do not obtain a finite list of
linear subspace inequalities, an a priori bound on the
number of solutions, or a finite precision decision at a
zero gap. The explicit diagram in Section~\ref{sec:plane}
illustrates why degree alone leaves part of the range
undetermined.

\par\medskip
\noindent\textbf{Use of AI.}
OpenAI Codex was used extensively for literature searches,
mathematical exploration, argument development and writing.
AI generated substantial parts of the mathematics and text
under human direction. Parts of this work have been checked
and understood by a human. This preprint has not undergone
independent peer review or formal verification.

\end{document}